\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Minimal types and intrinsic dimension}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Minimal Types and Intrinsic Dimension of Structural Realizability},
  pdfkeywords={Rational points, existential types, essential dimension, finite tests}}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{nequal}{2260}
  \pdfglyphtounicode{nelement}{2209}
  \pdfglyphtounicode{dashedarrowright}{21E2}
  \pdfglyphtounicode{notlessequal}{2270}
  \pdfglyphtounicode{subsetnoteql}{228A}
  \pdfglyphtounicode{tfm:txsyb/A}{1D538}
  \pdfglyphtounicode{tfm:txsyb/P}{2119}
  \pdfglyphtounicode{tfm:txsyb/Q}{211A}
  \pdfglyphtounicode{tfm:txmia/M}{1D510}
  \pdfglyphtounicode{tfm:txsy/L}{2112}
\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\Q}{\mathbb Q}
\newcommand{\M}{\mathfrak M}
\newcommand{\T}{\Omega}
\newcommand{\LL}{\mathcal L}
\newcommand{\up}{\mathord{\uparrow}}
\newcommand{\dn}{\mathord{\downarrow}}
\newcommand{\tpe}{\operatorname{tp}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\ed}{\operatorname{ed}}
\newcommand{\Br}{\operatorname{Br}}
\newcommand{\red}{\mathrm{red}}
\newcommand{\gen}[1]{\eta_{#1}}

\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\begin{document}
\title{Minimal Types and Intrinsic Dimension\\of Structural Realizability}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Given a finite-type scheme over a field, which parts of its geometry are forced by the list of field extensions over which it has a point?
We study this question for the image of a morphism to affine space on points over every field extension.
We order the existential types of field-valued tuples by inclusion and rank each minimal positive type by the least transcendence degree of a representative.
The largest rank gives the minimum dimension of a presentation.
The number of types of that rank is exactly the minimum number of top-dimensional irreducible components at this dimension.
Inside every presentation we may choose, for each top-rank type, any integral closed subscheme of this dimension having that generic type. These choices are independent and extend to an optimal closed presentation by adding lower-dimensional pieces if necessary.
We also characterize tests for implication from a fixed predicate.
We exhibit a nonsplit conic and a smooth plane quartic over the rationals for which both minima are one. One test suffices for the conic, whereas no finite list suffices for the quartic.
\end{abstract}


\section{Introduction}\label{sec:intro}

Suppose that a system of polynomial equations encodes a structure over a field \(k\).
For each extension \(F/k\) one records whether the system has a solution in \(F\).
Two systems can give identical answers even when the dimensions and numbers of components of their solution spaces differ considerably. For example, adding free variables or repeating a component leaves all answers unchanged.
Which parts of the geometry are forced by the answers alone?

Fix \(n\geq 0\) and write \(S=\A^n_k\).
A \emph{finite-type predicate} is an assignment of the form
\[
             P(F)=P_f(F)=f(X(F))\subseteq F^n\qquad(F/k),
             \quad f\colon X\longrightarrow S ,
\]
where \(X\) is a finite-type \(k\)-scheme. We call \(f\) a \emph{presentation}.
Equality and inclusion of predicates are tested on all extensions of \(k\).
For \(n=0\) the answer is a truth value, and we write \(P_X\) for the condition \(X(F)\ne\varnothing\).
Allowing \(n>0\) records which prescribed tuples of parameters can be realized.
We allow nonseparated schemes. Dimension means total Krull dimension over \(k\). We count irreducible components over \(k\) and give each its reduced structure when considering points or rational maps.

For \(P\ne 0\) define its \emph{intrinsic dimension} and \emph{component count} by
\begin{equation}\label{eq:opt}
  d(P)=\min_{P_f=P}\dim X,\qquad
  q(P)=\min_{\substack{P_f=P\\ \dim X=d(P)}} c_{d(P)}(X),
\end{equation}
where \(c_i(X)\) counts the components of dimension \(i\).
The dimension constraint in the second minimum matters. Taking a product with \(\A^{d(P)+1}_k\) would remove every component of dimension \(d(P)\) without changing \(P\).

A pair \((F,a)\), with \(a\in F^n\), has a type consisting of all finite-type predicates true of \(a\) in \(F\). Order types by inclusion. The types containing \(P\) are \emph{positive} for \(P\). Write \([P]\) for their set and \(\M(P)=\min[P]\).
The rank \(\rho(m)\) of a minimal type is the least transcendence degree over \(k\) of a finitely generated representative.
For a point \(x\in X\), its type is that of \(\kappa(x)\) marked by the tuple induced by \(f\).
For an integral subscheme we use the type of its generic point. A type in \(\M(P)\) of largest rank will be called a \emph{top-rank type} of \(P\).

\Needspace{12\baselineskip}
\begin{theorem}[Optimal presentations]\label{thm:main}
Let \(k\) be any field and \(P\ne 0\) a finite-type predicate.
\begin{enumerate}
\item Every positive type lies above a minimal positive type. Every \(m\in\M(P)\) has a finitely generated representative. One has
\begin{equation}\label{eq:counts}
  d(P)=\max_{m\in\M(P)}\rho(m),\qquad
  q(P)=\#\{m\in\M(P):\rho(m)=d(P)\}.
\end{equation}
\item In every presentation \(f\colon X\to S\), each top-rank type occurs on an integral closed subscheme of dimension \(d(P)\). Choose one such subscheme for each top-rank type. They are exactly the top-dimensional components of some reduced closed \(Y\subseteq X\) presenting \(P\) and attaining both minima in \eqref{eq:opt}.
\item In any two presentations attaining both minima, the top-dimensional components correspond by their generic types. Every piecewise morphism over \(S\) between these presentations sends each top-dimensional generic point to its prescribed counterpart. Matched components admit generically finite dominant rational maps over \(S\) in both directions.
\end{enumerate}
\end{theorem}

Here a piecewise morphism is given by morphisms on the pieces of a finite locally closed partition of the reduced source. The bijection in (iii) concerns generic points and does not specify the rational maps between the components. For the correspondence between function-field embeddings and maps of models, see \cite[\S1.2]{Clark}.

The proof uses the closure of the image of a point defined over a field of least possible transcendence degree. Its point condition isolates the chosen minimal type from all other minimal types of equal or higher rank. Conditions of this form cover the positive type space, so finitely many suffice. The same argument describes the topology of \(\M(P)\) and explains the role of lower-dimensional pieces.

\paragraph{Relation to earlier work.}
The functor recording existence of a rational point is the detection functor of canonical dimension theory. See Merkurjev \cite[\S4]{Merkurjev} and Karpenko and Reichstein \cite[\S3b]{KR}.
For images in affine space, Daans, Dittmann and Fehm
\cite[Lemma~6.13 and Corollary~6.23]{DDF}
give the criterion for inclusion by piecewise morphisms and identify the minimum presentation dimension with the essential dimension of the image functor.
We recall both results with proofs. The dimension equality provides a starting point for \eqref{eq:counts}.
As we explain after Proposition~\ref{prop:pieces}, piecewise comparison alone gives some optimal closed presentation inside any given one. Theorem~\ref{thm:main} identifies the generic types that must occur, counts the top-dimensional components they force and allows their representatives to be prescribed independently.

The ordered space used below is the compact, constructible version of the space associated with a distributive lattice in Priestley duality \cite{Priestley}. Positive type spaces and their spectral topology are discussed by Haykazyan \cite{Haykazyan}. We make both positive and negative answers open. The separation and extremal-point arguments are standard facts of ordered topology \cite[\S\S2, 5]{BM}. Their role here is to connect field tests to a geometric rank and to the number of components.
Section~\ref{sec:space} gives the construction.
Section~\ref{sec:proof} proves Theorem~\ref{thm:main} and characterizes the antichains that occur as minimal types.
Section~\ref{sec:tests} relates dimension to descent and finite tests.
Section~\ref{sec:curves} shows that a finite complete list of tests may fail to exist even for \(d(P)=q(P)=1\). Section~\ref{sec:prime} gives an example in which two tests suffice but a finite decomposition into join-prime predicates is impossible.

\section{Images and the order on types}\label{sec:space}

\subsection{Geometric comparison}

Write \(\LL=\LL_{k,n}\) for the set of finite-type predicates, ordered by pointwise inclusion. Disjoint union and fiber product over \(S\) give joins and meets, respectively. The bottom element \(0\) is presented by the empty scheme and the top element \(1\) by \(S\) itself.
Reduction leaves the predicate unchanged. A finite affine open cover presents the same predicate by the disjoint union of its members. This replacement can duplicate components. When constructing a closed subscheme we retain the given presentation.

On an affine chart, membership of \(a\) in \(P_f(F)\) is expressed by polynomial equations in \(a\) and auxiliary variables quantified over \(F\). Conversely, an inequation \(h\ne 0\) can be expressed by \(ht=1\) with one additional variable. Finite disjunctions of such systems therefore give exactly the existential ring formulas with constants in \(k\), up to equivalence on extensions of \(k\). In particular \(\LL\) is a set.

If \(Z\subseteq X\) is locally closed we write \(P_{f|Z}\) for its image predicate, using the reduced structure. We denote the tuple given by \(x\in X\) by \(a_x\in\kappa(x)^n\).
For integral \(Z\), let \(\gen Z\) be its generic point and \(k(Z)=\kappa(\gen Z)\).

\begin{prop}[Piecewise comparison {\cite[Lemma~6.13]{DDF}}]\label{prop:pieces}
Let \(f\colon X\to S\) and \(g\colon W\to S\) be presentations.
The following conditions are equivalent.
\begin{enumerate}
\item \(P_f\le P_g\).
\item \(a_x\in P_g(\kappa(x))\) for every scheme point \(x\) of \(X\).
\item \(X_{\red}\) has a finite partition into reduced locally closed subschemes admitting morphisms to \(W\) over \(S\).
\end{enumerate}
\end{prop}
\begin{proof}
The first condition applied to the canonical \(\kappa(x)\)-point gives the second.
For the third, work by Noetherian induction on reduced closed subschemes of \(X\). On a nonempty such subscheme take an irreducible component \(Z\). The second condition gives a \(k(Z)\)-point of \(W\) over \(a_{\gen Z}\).
Choose an affine neighborhood of its image. Clearing denominators in finitely many coordinates extends this point to a morphism on a nonempty open of \(Z\). The equations for the target and the equalities of coordinates in \(S\) hold there because they hold generically and \(Z\) is integral. Removing the other components gives a nonempty relatively open piece. Apply induction to its reduced closed complement.
Finally, any point with values in a field factors through the piece containing its image. Composing with the corresponding morphism gives the first condition.
\end{proof}

\begin{remark}[What piecewise comparison already gives]\label{rem:inside}
Choose a presentation \(g\colon W\to S\) attaining the two minima in \eqref{eq:opt}, which exist by well-ordering. Let \(f\colon X\to S\) be any other presentation of \(P\). Apply Proposition~\ref{prop:pieces} to \(P_g\le P_f\) and refine the pieces of \(W\) into integral locally closed strata. Let \(Y\) be the reduced union of the closures in \(X\) of their images. On field-valued points one has
\[
                   P_g\le P_{f|Y}\le P_f.
\]
The closure of an image has dimension at most that of its stratum, by the inclusion of function fields. Thus \(\dim Y\le d(P)\). A stratum of dimension \(d(P)\) contains the generic point of a component of that dimension in \(W\), and different such strata contain different generic points. Hence \(c_{d(P)}(Y)\le q(P)\). Both inequalities are equalities by minimality. This argument leaves open which top-dimensional components of \(Y\) one can choose.
\end{remark}

\subsection{The compact ordered space}

For a marked field \((F,a)\) put
\[
   \tpe(F,a)=\{Q\in\LL:a\in Q(F)\},\qquad
   \T=\{\tpe(F,a):F/k,\ a\in F^n\}\subseteq\{0,1\}^{\LL}.
\]
For \(n=0\) we denote the type of \(F\) by \(e_F\). The notation
\(t_f(x)=\tpe(\kappa(x),a_x)\) records the type of a point.
An embedding over \(k\) taking one marked tuple to another implies inclusion of the corresponding types. The converse need not hold. For example, over infinite \(k\) every nonempty open of \(\A^1_k\) has a \(k\)-point. Proposition~\ref{prop:dense} below gives \(e_{k(t)}\le e_k\), although \(k(t)\) cannot embed into \(k\) over \(k\).
We give \(\T\) the induced product topology with discrete factors and order it by inclusion. For \(A\subseteq\T\) let \(\up A\) and \(\dn A\) denote its upper and lower closures in the order, and let \(\overline A\) denote its topological closure. For a singleton we omit the braces.

\begin{lemma}[Compactness and separation]\label{lem:space}
The space \(\T\) is compact Hausdorff and its order is closed in \(\T^2\).
If \(K\) is a closed upper set and \(G\) an open upper set with \(K\subseteq G\), there exists \(Q\in\LL\) with \(K\subseteq[Q]\subseteq G\).
In particular the sets \([Q]\) are exactly the clopen upper sets.
\end{lemma}
\begin{proof}
A vector in the closure of \(\T\) specifies a finitely satisfiable family of existential formulas and negations, with new constants for the marked tuple. Add the field axioms and the diagram of \(k\), including the inequalities between distinct constants. First-order compactness \cite{Marker} gives a field with an embedded copy of \(k\) realizing the vector. Thus \(\T\) is closed in the compact Hausdorff product. Failure of an order relation is witnessed by one coordinate, hence is open.

For \(u\in K\) and \(v\notin G\) we have \(u\nleq v\), so a predicate belongs to \(u\) and is absent from \(v\). For fixed \(u\), compactness of \(\T\setminus G\) yields a finite meet of these predicates true at \(u\) with truth set contained in \(G\).
A finite join suffices to cover \(K\) by compactness. Empty meets and joins are allowed. Each \([Q]\) is a clopen upper set by construction, and taking \(K=G\) proves the converse.
\end{proof}

\begin{lemma}[Extremal types]\label{lem:min}
Every nonempty closed upper set is generated upward by its minimal elements. Dually every nonempty closed lower set is generated downward by its maximal elements.
In particular, for \(P,Q\ne0\),
\[
   [P]=\up\M(P),\qquad
   P\le Q\ \Longleftrightarrow\
    \forall m\in\M(P)\ \exists v\in\M(Q)\ \text{with } v\le m .
\]
\end{lemma}
\begin{proof}
In a closed upper set containing \(u\), intersect with \(\dn u\). This compact space is nonempty. For each chain in it, the closed lower sections of the members of the chain have the finite intersection property and thus a common point. Zorn's lemma gives a minimal element below \(u\). Reversing the order proves the dual assertion. The displayed criterion follows by taking upper closures.
\end{proof}

\begin{prop}[Comparison with a generic type]\label{prop:dense}
For \(f\colon V\to S\) with \(V\) integral and any \((E,b)\), one has
\[
  t_f(\gen V)\le \tpe(E,b)
  \quad\Longleftrightarrow\quad
  b\in P_{f|U}(E)\ \text{for every nonempty open } U\subseteq V .
\]
\end{prop}
\begin{proof}
Each indicated predicate holds at the generic point. Conversely a predicate holding there gives, as in Proposition~\ref{prop:pieces}, a morphism over \(S\) from some such \(U\) to a presentation of that predicate. An \(E\)-point of \(U\) over \(b\) then verifies it.
\end{proof}

For \(n=0\) the criterion says that the images of \(V(E)\) are dense in the \(k\)-scheme \(V\). Density is tested on opens defined over \(k\). When \(E=k\) this is the familiar criterion for \(k\) to be existentially closed in \(k(V)\) \cite[Fact~2.3]{Pop}. In particular, for \(L/k\) finite,
\begin{equation}\label{eq:finite}
           e_L\le e_E\quad\Longleftrightarrow\quad
           L\text{ admits a }k\text{-embedding into }E .
\end{equation}
This follows by taking \(V=\Spec L\).

\section{Ranks and optimal closed subschemes}\label{sec:proof}

Whenever a type \(m\) has a finitely generated representative, set
\[
 \rho(m)=\min\{\trdeg_k F:\ F/k\text{ finitely generated},\
                         a\in F^n,\ \tpe(F,a)=m\}.
\]
The following lemma supplies the representatives needed in the proof. The residue-field argument is related to the one for incompressible varieties in \cite[Lemma~6.10]{DDF}. Here it applies separately to each minimal positive type.

\begin{lemma}[Realization inside a presentation]\label{lem:realization}
Let \(P=P_f\ne0\), where \(f\colon X\to S\), and let \(m\in\M(P)\).
\begin{enumerate}
\item For any representative \((E,b)\) of \(m\), the image \(x\in X\) of any lift of \(b\) to \(X(E)\) satisfies \(t_f(x)=m\). In particular \(m\) has a finitely generated representative and
\[
          \rho(m)\le \trdeg_k E,\qquad \rho(m)\le\dim X .
\]
\item There exists an integral closed \(Z_m\subseteq X\) with \(t_f(\gen{Z_m})=m\) and \(\dim Z_m=\rho(m)\).
\item For every such choice of \(Z_m\), the clopen neighborhood
\[
          N_m=[P_{f|Z_m}]\cap\M(P)
\]
of \(m\) in \(\M(P)\) satisfies
\begin{equation}\label{eq:drop}
         v\in N_m,\quad v\ne m\quad\Longrightarrow\quad
                        \rho(v)<\rho(m).
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
The lift gives a \(k\)-embedding \(\kappa(x)\hookrightarrow E\) carrying \(a_x\) to \(b\).
Thus \(t_f(x)\le m\). Since \(t_f(x)\) contains \(P\), minimality gives equality. The residue field is finitely generated over \(k\) and
\(\trdeg_k\kappa(x)=\dim\overline{\{x\}}\), proving (i).

Choose \((F,a)\) of type \(m\) with \(\trdeg_k F=\rho(m)\), lift its tuple, and take the reduced closure of the image \(x\) in \(X\). By (i),
\[
      \rho(m)\le\trdeg_k\kappa(x)\le\rho(m).
\]
The closure therefore has the required dimension and generic type.

For (iii), lift a representative of \(v\) into \(Z_m\). Its image \(z\) has type \(v\) by (i) applied to \(X\). Hence \(\rho(v)\le\dim\overline{\{z\}}\le\dim Z_m\).
If \(\rho(v)=\dim Z_m\), then \(z=\gen{Z_m}\), since a proper closed subset of an integral finite-type \(k\)-scheme has strictly smaller dimension. This forces \(v=m\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Lemmas~\ref{lem:min} and~\ref{lem:realization}, the ranks form a nonempty set of integers bounded by the dimension of any presentation. Write \(D\) for their maximum.
In the given \(X\), make the prescribed choices for types of rank \(D\), and choose one \(Z_m\) as in Lemma~\ref{lem:realization} for each remaining minimal type. Then
\begin{equation}\label{eq:cover}
             [P]=\bigcup_{m\in\M(P)}[P_{f|Z_m}].
\end{equation}
Indeed, every set on the right lies in \([P]\), and each positive type lies above a minimal type covered on the right.

The sets in \eqref{eq:cover} are clopen. We use compactness of \([P]\) to take a finite subcover indexed by \(I\subseteq\M(P)\). No compactness assumption on \(\M(P)\) is needed. By \eqref{eq:drop}, a type of rank \(D\) belongs only to its own member of this cover. Thus all types of rank \(D\) lie in \(I\), and in particular there are finitely many of them. Put
\[
                     Y=\left(\bigcup_{m\in I}Z_m\right)_{\red}\subseteq X .
\]
A field-valued point of this union factors through a member containing its image, so \(P_{f|Y}=P\). We have \(\dim Y=D\), giving \(D=d(P)\).
The chosen \(D\)-dimensional subschemes are distinct since their generic types differ. None contains another. They are exactly the components of \(Y\) of dimension \(D\).

Conversely, if \(W\) presents \(P\) and has dimension \(D\), each integral closed subscheme of dimension \(D\) in \(W\) is a component with its reduced structure.
Lemma~\ref{lem:realization} therefore forces a separate component for each rank-\(D\) type. This proves both equalities and the assertion about prescribed components.

Suppose now that \(f\colon X\to S\) and \(g\colon W\to S\) attain both minima. In each scheme there is exactly one top-dimensional component for each top-rank type, and these exhaust the components of dimension \(D\). Fix any piecewise morphism \(X_{\red}\to W\) over \(S\), which exists by Proposition~\ref{prop:pieces}. Let \(V\) be a top-dimensional component of \(X\) with generic type \(m\). On the piece containing \(\eta_V\), let \(y\in W\) be its image. The residue-field embedding \(\kappa(y)\hookrightarrow k(V)\) respects the marked tuples. Therefore
\[
                  P\in t_g(y)\subseteq m,\qquad t_g(y)=m
\]
by minimality. It follows that \(\trdeg_k\kappa(y)\ge \rho(m)=D\). Thus \(y\) is the generic point of the unique component \(V'\) of \(W\) with type \(m\), independently of the chosen piecewise morphism.

The inclusion \(k(V')\hookrightarrow k(V)\) now gives a dominant rational map \(V\dashrightarrow V'\) over \(S\) by spreading out on affine neighborhoods. This extension is finite since it is finitely generated and the two fields have equal transcendence degree over \(k\). Reversing \(X,W\) gives the other map. This proves (iii) without any assertion of birationality.
\end{proof}

\begin{cor}[Smooth presentations]\label{cor:smooth}
If \(k\) is perfect, a finite disjoint union of smooth integral \(k\)-varieties attains both minima.
\end{cor}
\begin{proof}
For each \(Z_m\) take a nonempty smooth affine open \(U_m\). Such an open exists since the generic point of an integral scheme of finite type over a perfect field is smooth over the field. Its generic point still represents \(m\). The upper sets for all these opens again cover \([P]\) and satisfy \eqref{eq:drop}. Select a finite subcover and take the disjoint union of its opens.
\end{proof}

The order of the steps in this argument is useful. If one first chooses a finite cover by integral closed subschemes and then removes their singular loci, the resulting opens may miss types previously covered at singular points.

\subsection{Topology of minimal types}

\begin{cor}[Rank strata]\label{cor:topology}
The set of minimal types of rank at most \(r\) is relatively open in \(\M(P)\). Each rank stratum is discrete in its subspace topology. The space \(\M(P)\) is scattered, and its \((d(P)+1)\)-st derived set is empty. For countable \(k\), \(\M(P)\) is countable.
\end{cor}
\begin{proof}
The neighborhoods \(N_m\) in Lemma~\ref{lem:realization} give the first two claims. In any nonempty subspace, choose a point of least rank. Its neighborhood \(N_m\) isolates it there, proving scatteredness. Starting with \(\M(P)\) and deleting the isolated points at each step, after \(j\) steps all remaining points have rank at least \(j\), by induction using \eqref{eq:drop}. For countable \(k\), finitely generated fields up to \(k\)-isomorphism and finite tuples in them have only countably many finite descriptions by generators, polynomial relations and fractions.
\end{proof}

\begin{example}[An image with parameters]\label{ex:affine}
For \(S=\A^n_k\) consider the identity \(S\to S\), which presents \(1\).
A marked tuple determines a scheme point \(x\in S\) by its ideal of polynomial relations. Comparable types determine the same point, since both equations and inequations are predicates. Among all tuples giving \(x\) the type of the residue field with its coordinate tuple is least. Consequently \(\M(1)\) has one element for every scheme point of \(S\), of rank \(\dim\overline{\{x\}}\). Indeed, the coordinate tuple generates \(\kappa(x)\) over \(k\) as a field, and every representative contains a copy of it.
Thus \(d(1)=n\) and \(q(1)=1\), even though all fibers of the identity have dimension zero.
\end{example}

\subsection{Which antichains occur?}

The geometric origin of an antichain places a local condition on the residue fields in its models. The next criterion combines this condition with a single closure condition in \(\T\).

\begin{prop}[Inverse criterion]\label{prop:inverse}
Let \(A\subseteq\T\) be a nonempty antichain of types admitting finitely generated representatives. Then \(A=\M(P)\) for a finite-type predicate \(P\) if and only if both conditions below hold.
\begin{enumerate}
\item \(\overline A\subseteq\up A\).
\item For each \(m\in A\) there is an integral finite-type \(V_m\) of dimension \(\rho(m)\) with a morphism \(h_m\colon V_m\to S\) of generic type \(m\) and a nonempty open \(U_m\subseteq V_m\) such that
\[
               t_{h_m}(z)\in\up A\quad \text{for every }z\in U_m .
\]
\end{enumerate}
The predicate is unique and is presented by a finite disjoint union of such opens.
\end{prop}
\begin{proof}
Necessity follows from closedness of \([P]=\up A\) and Lemma~\ref{lem:realization}, taking \(U_m=V_m=Z_m\). Conversely, (i) gives \(\up A=\up\overline A\), a closed set since it is the projection of a compact part of the closed order relation. By (ii), every tuple lifted to \(U_m\) has type above a residue-field type in \(\up A\). Thus \([P_{h_m|U_m}]\) lies in \(\up A\) and contains \(m\). These sets cover \(\up A\), so a finite subcover gives a presentation. Its minimal types are exactly \(A\) because \(A\) is an antichain. Uniqueness follows from Lemma~\ref{lem:min}.
\end{proof}

\subsection{Computing the component count from fibers}

For a scheme point \(x\in f(X)\subseteq S\), let \(P_x\) be the unmarked point predicate of \(X_x=X\times_S\Spec\kappa(x)\) over \(\kappa(x)\).
Write \(s(x)=\trdeg_k\kappa(x)\). The first equality recovers the dimension formula of \cite[Lemma~6.8, (6.2)]{DDF} in view of Proposition~\ref{prop:ed}. See also \cite[Theorem~11.4]{Merkurjev} for the generic fiber bound. The second formula counts the components contributed by the maximizing fibers.

\begin{cor}[Fiber formulas]\label{cor:fibers}
For \(P=P_f\ne0\) one has
\[
 d(P)=\max_{x\in f(X)}\bigl(s(x)+d(P_x)\bigr),\qquad
 q(P)=\sum_{\substack{x\in f(X)\\s(x)+d(P_x)=d(P)}}q(P_x).
\]
Only finitely many scheme points attain the maximum.
\end{cor}
\begin{proof}
As in Example~\ref{ex:affine}, comparable types have the same scheme point \(x\) in \(S\). A tuple giving \(x\) is equivalent to an embedding of \(\kappa(x)\) in its field, with the tuple given by the images of the coordinate functions. The types over \(x\) thus correspond in an order-preserving and order-reflecting way to unmarked types over \(\kappa(x)\).
Indeed a marked predicate restricts to its fiber at \(x\). Conversely each finite system over \(\kappa(x)\) can be written with coefficients that are rational functions of the coordinates. Clearing the denominators, which are nonzero at \(x\), gives a marked predicate with the required restriction. Finite disjunctions give the general case.

Consequently the minimal positive types over \(x\) correspond exactly to \(\M(P_x)\). Their ranks increase by \(s(x)\) on passage to the marked setting, by additivity of transcendence degree and finite generation of \(\kappa(x)/k\). The two formulas follow from Theorem~\ref{thm:main}. Types over distinct points of \(S\) are distinct. Each maximizing point contributes at least one of the finitely many top-rank types.
\end{proof}

\begin{example}[A special fiber contributing a top component]\label{ex:special}
We specialize the construction of \cite[Example~6.22]{DDF} and compute its component count. Let \(S=\A^1_{\Q}\) and let \(f\) be the disjoint union of the inclusion \(S\setminus\{0\}\hookrightarrow S\) and the constant map to \(0\) from a nonsplit conic \(A/\Q\).
A nonzero parameter is always realized, while \(0\) is realized over \(F\) precisely when \(A(F)\ne\varnothing\).
At the generic point the pair \((s(x),d(P_x))\) is \((1,0)\).
At \(0\) it is \((0,1)\) by Proposition~\ref{prop:curve} below. All other closed points give \((0,0)\).
Each maximizing fiber has component count one. Thus \(d(P_f)=1\) and \(q(P_f)=2\).
In particular no integral curve can present this predicate.
\end{example}

\section{Dimension, witnesses and complete tests}\label{sec:tests}

\subsection{Fields of definition}

Throughout this section assume \(P\ne0\). For \(a\in P(F)\), define
\[
   \ed_k(a;P,F)=
      \min_{\substack{k\subseteq L\subseteq F\\a\in P(L)}}\trdeg_k L,
   \qquad
   \ed_k(P)=\sup_{F/k,\ a\in P(F)}\ed_k(a;P,F).
\]
Here \(P(L)\) is viewed inside \(F^n\). Descent requires both the tuple and a realization over \(L\).
This is essential dimension for the image functor.

\begin{prop}[Descent at a minimal type]\label{prop:ed}
If \(\tpe(F,a)=m\in\M(P)\), then \(\ed_k(a;P,F)=\rho(m)\), attained on a finitely generated subfield of \(F\).
In particular one recovers the equality \(\ed_k(P)=d(P)\) of \cite[Corollary~6.23]{DDF}.
\end{prop}
\begin{proof}
Any eligible subfield \(L\) has \(\tpe(L,a)\le m\) and is positive, hence has type \(m\). Lemma~\ref{lem:realization}(i) bounds its transcendence degree below by \(\rho(m)\). Conversely, \(a\) lifts to the subscheme \(Z_m\) of that lemma, since \(P_{f|Z_m}\in m\) for a presentation \(f\) of \(P\). The image of this lift yields a residue field inside \(F\) of transcendence degree at most \(\dim Z_m=\rho(m)\).

For arbitrary \((F,a)\) positive for \(P\), lift to a dimension-\(d(P)\) presentation and take the field of the image point as before. This gives \(\ed_k(P)\le d(P)\), with equality at any type of maximum rank by Theorem~\ref{thm:main}.
\end{proof}

\begin{cor}[Canonical dimension]\label{cor:canonical}
For \(n=0\) and \(X/k\) smooth, proper and geometrically integral, one recovers the rational self-map formula for canonical dimension \cite[\S4]{Merkurjev},
\[
      d(P_X)=\min_{\varphi\colon X\dashrightarrow X}
                          \dim\overline{\varphi(X)} .
\]
Here the closure is taken from the domain of definition of the rational map.
\end{cor}
\begin{proof}
Let \(Z\) be the reduced image closure of such a map. It is proper, and after any extension \(F/k\) we have a rational map \(X_F\dashrightarrow Z_F\). A point of \(X(F)\) is smooth, so the Lang--Nishimura lemma \cite[Theorem~3.6.11]{Poonen} gives a point of \(Z(F)\). The reverse implication follows from inclusion, giving \(d(P_X)\le\dim Z\).
Conversely, Theorem~\ref{thm:main} supplies a closed presentation \(Y\subseteq X\) of dimension \(d(P_X)\).
A point of \(Y(k(X))\) gives a rational self-map of \(X\) with image in \(Y\).
\end{proof}

\subsection{One failure and a uniform test}

There are two different questions. For a given competitor \(Q\), how small a field witnesses a failure of \(P\le Q\)? For a fixed \(P\), can a single finite list test \(P\le Q\) simultaneously for all \(Q\)? If \(P\nleq Q\), let
\[
  \tau(P,Q)=\min\{\trdeg_k F:\ P(F)\setminus Q(F)\ne\varnothing\}.
\]
For any presentation \(f\colon X\to S\) of \(P\) one has
\begin{equation}\label{eq:witness}
  \tau(P,Q)=
  \min\{\dim Z:\ Z\subseteq X\text{ integral closed},\
                         a_{\gen Z}\notin Q(k(Z))\}\le d(P).
\end{equation}
Indeed, the generic tuple of each indicated \(Z\) witnesses failure. Conversely lift a failing tuple into \(X\) and take the closure of its image. The residue-field tuple still fails \(Q\), since a realization would persist over the original field. The inequality follows by applying the equality to a minimum-dimensional presentation. Thus failure always has a finitely generated witness.

A \emph{test} specifies one marked field \((F,a)\) and asks whether \(a\in Q(F)\). For \(n=0\) this asks whether a scheme has an \(F\)-point. For \(n>0\) two different tuples in the same field count as two tests. We count observations without assuming that the answer to a query is computable. We identify a family of tests with its set \(T\subseteq\T\) of types whenever repetitions are immaterial.
For fixed \(P\), call \(T\) \emph{complete for implication from \(P\)} if
\[
       T\cap[P]\subseteq[Q]\quad\Longrightarrow\quad P\le Q
       \qquad\text{for every }Q\in\LL .
\]

The closure criterion below is an application of Priestley separation. Its numerical content comes from the ranks of the required types.

\begin{theorem}[Complete implication tests]\label{thm:tests}
Let \(P\ne0\) and \(T_+=T\cap[P]\). Then
\[
    T\text{ is complete for implication from }P
           \quad\Longleftrightarrow\quad \M(P)\subseteq\overline{T_+}.
\]
For finite \(T\) this is equivalent to \(\M(P)\subseteq T\).
A finite complete family exists exactly when \(\M(P)\) is finite. In that case, among finite complete families the least number of tests is \(\#\M(P)\) and the least possible maximum transcendence degree of the testing fields is \(d(P)\). Both bounds are attained by the same family of finitely generated marked fields.
\end{theorem}
\begin{proof}
Any \([Q]\) containing \(T_+\) contains its closure and hence, under the stated condition, all of \(\up\M(P)=[P]\).
Conversely, suppose \(m\in\M(P)\setminus\overline{T_+}\).
The compact set \(\overline{T_+}\) is contained in \([P]\).
No member is below \(m\), by minimality. Thus \(K=\up\overline{T_+}\) is a closed upper set contained in the open upper set \([P]\setminus\dn m\).
Lemma~\ref{lem:space} gives a predicate \(Q\) with
\[
                    K\subseteq[Q]\subseteq[P]\setminus\dn m .
\]
This strict subpredicate agrees with \(P\) on all tests in \(T\), including the negative ones.

Finite sets are closed. Each required type must therefore occur in a finite complete family. Every representative of a top-rank type has transcendence degree at least \(d(P)\) by Lemma~\ref{lem:realization}. Taking one representative of least transcendence degree for each minimal type attains the bounds.
\end{proof}

For a number field \(k\) in the unmarked case, a finite complete family consisting of number fields exists exactly when \(d(P)=0\). Indeed, if \(d(P)=0\), every minimal type is of top rank and there are finitely many, each represented by a finite extension. The converse follows from Theorem~\ref{thm:tests}.
This criterion concerns finite lists. An infinite family enters through its closure.

\subsection{Two-sided identification}

For exact identification of \(P\), the negative answers also matter. The following version allows prior information. Let \(L\) be a closed upper set and \(U\) an open upper set with \(L\subseteq[P]\subseteq U\). The candidates are the \(Q\in\LL\) satisfying \(L\subseteq[Q]\subseteq U\).
For example, prior positive and negative test sets \(T_+,T_-\) consistent with \(P\) give these bounds by taking \(L=\up\overline{T_+}\) and \(U=\T\setminus\dn\overline{T_-}\). This follows because each \([Q]\) is closed and upper and its complement is closed and lower.

\begin{prop}[Finite identification]\label{prop:identify}
A finite list of additional tests, labelled by the answers for \(P\), singles out \(P\) among the candidates exactly when its types include
\begin{equation}\label{eq:extrema}
       \bigl(\M(P)\setminus L\bigr)
       \ \cup\
       \bigl(\max(\T\setminus[P])\cap U\bigr).
\end{equation}
In particular, the cardinality of this union is the optimal finite list size when finite. Otherwise no finite list suffices. The necessity holds for the tests along every adaptive procedure that always identifies the correct candidate and terminates at \(P\).
\end{prop}
\begin{proof}
The prescribed positives together with \(L\) force \([P]\). By Lemma~\ref{lem:min} each negative type in \(U\) lies below a maximal negative type, itself in \(U\) since \(U\) is upper. The prescribed negatives and the bound \(U\) thus exclude all negative types.

Write \(D_+\) and \(D_-\) for the finite additional positive and negative sets.
If a required positive \(m\) is missed, \(L\cup\up D_+\) is closed upper and contained in \([P]\setminus\dn m\) by minimality. Separation gives a strictly smaller candidate matching all answers.
If a required negative \(b\) is missed, then
\[
           [P]\cup\up b\ \subseteq\ U\setminus\dn D_- .
\]
Indeed, \(b\) is maximal negative and untested, so no tested negative lies above it. The left side is closed upper and the right side open upper. Separation now gives a strictly larger candidate matching all answers. In an adaptive procedure the same answers produce the same successive queries and the same stopping decision.
\end{proof}

\section{Curves and the number of necessary tests}\label{sec:curves}

In this section \(k\) is a number field and \(n=0\). Curves are separated. The genus of a smooth geometrically integral curve is the genus of its smooth projective completion. For a curve \(U\), call a finite extension \(E/k\) \emph{minimal for \(U\)} if \(U(E)\ne\varnothing\) and no proper intermediate field \(k\subseteq L\subsetneq E\) has a point of \(U\). We take these fields up to \(k\)-isomorphism.

\begin{prop}[Minimal types of a curve]\label{prop:curve}
Let \(U/k\) be a smooth geometrically integral curve with \(U(k)=\varnothing\).
Then
\[
   \M(P_U)=\{e_{k(U)}\}\ \cup\
     \{e_E:E/k\text{ minimal for }U,\ \#U(E)<\infty\}.
\]
The generic type has rank one and every other minimal type has rank zero. In particular \(d(P_U)=q(P_U)=1\).
\end{prop}
\begin{proof}
Every positive type dominates the type of the residue field of some point of \(U\). Such a point is generic or closed. If a closed point field \(L\) had \(e_L\le e_{k(U)}\), it would embed in \(k(U)\) by \eqref{eq:finite}. Geometric integrality makes \(k\) algebraically closed in \(k(U)\), so \(L=k\), a contradiction. Any positive type below \(e_{k(U)}\) must therefore equal it. This minimal type has rank one, since a representative of rank zero would be a finite extension with a point and would embed into \(k(U)\).

All other minimal types come from closed points. For finite \(E/k\), Proposition~\ref{prop:dense} gives
\begin{equation}\label{eq:infinite}
          e_{k(U)}\le e_E\quad\Longleftrightarrow\quad U(E)\text{ is infinite}.
\end{equation}
Indeed, a proper closed subset is finite and each closed point gives only finitely many \(E\)-points. A finite set of \(E\)-points has closed images and cannot be dense. By \eqref{eq:finite}, comparison with smaller positive finite-extension types is precisely comparison by embeddings. Thus minimality of \(e_E\) requires the two stated conditions. Conversely, under these conditions, any positive type below \(e_E\) dominates a closed point type by \eqref{eq:infinite}. Its residue field embeds into \(E\) and must equal \(E\) up to isomorphism. This proves sufficiency.
\end{proof}

\begin{cor}[One test or infinitely many]\label{cor:curves}
For a nonsplit smooth projective conic \(A/k\), the single field \(k(A)\) is complete for implication from \(P_A\).
For a curve \(U\) as in Proposition~\ref{prop:curve} of genus at least two, no finite family is complete for implication from \(P_U\).
\end{cor}
\begin{proof}
A conic with a point over an extension is a projective line over that extension. All extensions of \(k\) are infinite. Thus every positive field has infinitely many points and the conic has just one minimal type.

For the second assertion, apply Faltings' theorem \cite{Faltings} to the smooth projective completion. Each number field has only finitely many points of \(U\). We show that there are infinitely many minimal fields. If a finite list \(E_1,\ldots,E_t\) exhausted them, let \(N/k\) be the compositum of their normal closures. Each \(E_i\) is nontrivial. Every positive finite extension contains a copy of some \(E_i\), by descent in degree.

Choose a nonconstant rational function on the completion. After deleting finitely many points from the target and taking the preimage, it gives a finite \'{e}tale map \(U_0\to V\) from a nonempty open in \(U\) onto an open in \(\A^1_k\).
The finite \'{e}tale cover \(U_0\times_k N\to V\) is integral by geometric integrality of \(U_0\).
Its source need not be geometrically integral over \(k\). To apply Hilbert irreducibility, take a primitive element of its function field over \(k(t)\). After shrinking \(V\), the finite algebra of the cover is generated by this element with its monic irreducible polynomial as defining relation. Indeed, the element and the expressions of finitely many algebra generators in its power basis involve only finitely many denominators. Hilbert irreducibility \cite[Proposition~3.3.5 and Theorem~3.4.1]{Serre} gives a point of \(V(k)\) where the specialized polynomial remains irreducible, so the fiber algebra is a field. If \(R\) is the fiber algebra of \(U_0\to V\) there, \(R\otimes_k N\) is a field. Hence \(R\) is itself a field, linearly disjoint from \(N\) over \(k\). It has a point of \(U\) and cannot contain a copy of any \(E_i\), a contradiction. Proposition~\ref{prop:curve} and Theorem~\ref{thm:tests} finish the proof.
\end{proof}

\paragraph{Fields of a prescribed degree.}
For curves of genus \(g\ge 2\) in Corollary~\ref{cor:curves}, there is also a fixed-degree refinement from Derickx \cite[Theorem~1.3]{Derickx}. If the completion has a \(k\)-divisor of degree \(h>2g\), it has infinitely many closed points of degree \(h\) whose residue fields have no proper intermediate field over \(k\). Only finitely many of these points are outside \(U\). Since \(U(k)=\varnothing\), each remaining field is minimal for \(U\). A single \(k\)-isomorphism class accounts for only finitely many such points by Faltings' theorem. Thus infinitely many distinct rank-zero minimal types already occur at degree \(h\), by \eqref{eq:finite}.

\begin{example}[Equal minima, different test requirements]\label{ex:fermat}
In \(\PP^2_{\Q}\) consider the curves
\[
             A:\ x^2+y^2+z^2=0,\qquad
             C:\ x^4+y^4+z^4=0 .
\]
The partial derivatives show that both are smooth over \(\overline{\Q}\). They are geometrically integral since any two positive-degree plane components would intersect at a singular point. Neither has a real point. The plane genus formula gives genera zero and three. Each has \(d=q=1\). A single test suffices for \(P_A\), whereas \(P_C\) needs infinitely many. A countable family suffices for \(P_C\) by Corollary~\ref{cor:topology}. Also, \(\tau(P_A,0)=0\), witnessed by \(\Q(i)\), even though the sole minimal type of \(P_A\) has rank one.
\end{example}

\subsection{Independent variation of the two finite counts}

We recall the facts on conics used here and in Section~\ref{sec:prime}.
A quaternion algebra determines a smooth projective conic which has a point over precisely the extensions splitting the algebra \cite[Proposition~1.3.2]{GS}. Over \(\Q\) any even finite set of finite primes occurs as the exact ramification set of a quaternion algebra. Splitting over a number field is equivalent to splitting at every place. At each ramified place the local quaternion class is the unique one of invariant \(1/2\) \cite[Main Theorem~14.6.1 and Corollary~14.6.5]{Voight}.
For a nonsplit conic \(A\) of class \(\alpha\), Amitsur's theorem \cite[Theorem~5.4.1]{GS} gives
\begin{equation}\label{eq:amitsur}
       \ker\bigl(\Br(\Q)\longrightarrow\Br(\Q(A))\bigr)
                 =\langle\alpha\rangle=\{0,\alpha\}.
\end{equation}

\begin{prop}[Prescribed finite counts]\label{prop:counts}
For any integers \(r\ge1\) and \(s\ge0\), there is a smooth proper \(\Q\)-scheme \(X\) with
\[
      d(P_X)=1,\qquad q(P_X)=r,\qquad \#\M(P_X)=r+s .
\]
In this presentation, deleting any one of the \(s\) zero-dimensional components changes the predicate.
\end{prop}
\begin{proof}
Fix an odd prime \(p\) and choose distinct primes \(p_1,\ldots,p_r\) different from \(p\). Let \(A_i\) correspond to ramification set \(\{p,p_i\}\).
Choose \(s\) pairwise nonisomorphic quadratic fields \(L_j\) in which \(p\) splits. Inductively choose a fresh prime \(\ell\ne p\) outside the supports of earlier radicands. Choose \(a\equiv1\bmod p\) and \(a\equiv\ell\bmod\ell^2\) by the Chinese remainder theorem. Then \(a\) is a square in \(\Q_p\) by Hensel's lemma and its odd valuation at \(\ell\) gives a new quadratic field \(\Q(\sqrt a)\). Put
\[
          X=\coprod_{i=1}^r A_i\ \amalg\
            \coprod_{j=1}^s \Spec L_j .
\]
Each summand has just one minimal type, respectively \(e_{\Q(A_i)}\) or \(e_{L_j}\).
The conic types are incomparable by \eqref{eq:amitsur}, and the quadratic types are incomparable by \eqref{eq:finite}.
A quadratic field cannot embed into the regular function field of a conic. Conversely no \(A_i\) has a point over any \(L_j\), since the local degree at a place over \(p\) is one. All the indicated types are therefore incomparable. Their upper closures cover \([P_X]\), so they are precisely its minima.
The ranks are one and zero as asserted. Testing over \(L_j\) detects the deletion of \(\Spec L_j\).
\end{proof}

\section{Finite tests and decomposition into prime predicates}\label{sec:prime}

A finite set of minimal types gives a finite union of principal upper sets.
For such a union to give a decomposition by finite-type predicates, these individual upper sets must themselves be clopen. We give an example in which one of them fails to be open.

\begin{lemma}[Principal upper sets]\label{lem:prime}
A nonzero \(P\in\LL\) is join-prime, meaning that \(P\le Q\vee R\) implies \(P\le Q\) or \(P\le R\), exactly when \(\M(P)\) is a singleton.
Moreover \(P\) is a finite join of join-prime predicates if and only if \(\M(P)\) is finite and \(\up m\) is clopen for every \(m\in\M(P)\).
\end{lemma}
\begin{proof}
A unique minimum belongs to at least one of \([Q]\) and \([R]\) whenever their union contains \([P]\). The set containing it contains all of \([P]\).
If \(m,v\) are distinct minima, the open upper sets \([P]\setminus\dn m\) and \([P]\setminus\dn v\) cover \([P]\). Each point \(w\) of either set has its closed upper set \(\up w\) inside the same set. Lemma~\ref{lem:space} supplies a clopen upper neighborhood there. Compactness gives a finite subcover. Grouping the neighborhoods according to the two open sets expresses \(P\) as a join of two strict subpredicates.

In a finite join of join-primes, each minimal type of the join must be the unique minimum of a summand containing it. Its upper closure is then the clopen truth set of that summand. Conversely, if the stated conditions hold, Lemma~\ref{lem:space} realizes each \(\up m\) by a predicate, which is join-prime by the first part. Their join is \(P\).
\end{proof}

\begin{theorem}[Two tests without finite prime decomposition]\label{thm:counterexample}
There is a smooth projective \(\Q\)-scheme \(X\) of pure dimension one for which two tests are necessary and sufficient for implication from \(P_X\), yet \(P_X\) is not a finite join of join-prime finite-type predicates.
\end{theorem}
\begin{proof}
We first use the comparison of splitting fields over finite extensions of number fields discussed in \cite[\S1]{KL}. This involves the whole family of finite extensions. The two individual tests in the theorem will instead be function fields.

Choose conics \(A,B\) over \(\Q\) ramified at \(\{2,3,5,7\}\) and \(\{2,3\}\), respectively.
For every number field \(E\),
\begin{equation}\label{eq:local}
                A(E)\ne\varnothing\quad\Longrightarrow\quad
                B(E)\ne\varnothing .
\end{equation}
Indeed, at every place over \(2\) or \(3\) the restricted local classes agree, and at all other places the class of \(B\) vanishes. Apply the local-global criterion. However \(B(\Q(A))=\varnothing\) by \eqref{eq:amitsur}.

Project \(A\) from a rational point of the plane off \(A\) to obtain a degree-two map \(\pi\colon A\to\PP^1\). Choose coordinates so that \(0,\infty\) are outside its branch locus. Form the fiber product
\[
                 C=A\times_{\PP^1}\PP^1,
       \qquad\text{using }\pi\text{ and }u\longmapsto u^3 .
\]
It is smooth since at each geometric point at least one map is \'{e}tale. Over \(\overline{\Q}(t)\) the two function field extensions have coprime degrees two and three, so their tensor product is a field. Thus the generic fiber of \(C_{\overline{\Q}}\to\PP^1_{\overline{\Q}}\) is integral. On each nonempty affine open of this base the finite flat algebra injects into that field, proving geometric integrality of \(C\). The double cover of the second \(\PP^1\) is branched at six simple points, three above each branch value of \(\pi\). Riemann--Hurwitz gives \(g(C)=2\).

The map \(C\to A\) has degree three. It also gives \(C(\Q)=\varnothing\), since \(A(\Q)=\varnothing\).
The nonzero class of \(B\) over \(\Q(A)\) survives over \(\Q(C)\), since restriction followed by corestriction multiplies it by three \cite[Proposition~4.2.10]{GS} and it has order two. Thus \(B(\Q(C))=\varnothing\).
Also \(C(\Q(B))=\varnothing\). A point would give a rational map from \(B\) to the proper curve \(C\), extending to a morphism by smoothness of \(B\). After base change to an algebraic closure a nonconstant map would contradict Riemann--Hurwitz. A constant image would be rational over \(\Q\) because \(\Q\) is algebraically closed in \(\Q(B)\).

Set \(X=C\amalg B\), a smooth projective scheme of pure dimension one, and put \(m=e_{\Q(C)}\), \(v=e_{\Q(B)}\).
Every point of \(C\) with closed image has a residue field giving a point on \(A\), hence on \(B\) by \eqref{eq:local}. A generic image gives an embedding of \(\Q(C)\). Since \([P_B]=\up v\), it follows that
\[
                          [P_X]=\up m\ \cup\ \up v .
\]
These two types are incomparable by the two nonexistence assertions. They are exactly the minima, so Theorem~\ref{thm:tests} gives the test count.

If \(\up m\) were clopen, it would be \([Q]\) for a finite-type predicate \(Q\).
As \(Q\) holds at the generic point of \(C\), it holds at the residue field of every point of some nonempty open of \(C\), by spreading out a lift. Choose a closed point in this open and call its number field \(E\). Then \(m\le e_E\), forcing \(C(E)\) to be infinite by \eqref{eq:infinite}. This contradicts Faltings' theorem. Lemma~\ref{lem:prime} gives the asserted failure of decomposition.
\end{proof}

In this example both minimal types have top rank. The two generic fields suffice to test implication from \(P_X\) to any competitor. The closed points of \(C\) prevent its generic type from defining a separate finite-type summand.

\Needspace{13\baselineskip}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\end{document}